\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\definecolor{rust}{RGB}{155,53,24}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Frege’s Final Uniqueness Theorem on the Geometric Foundations of Arithmetic Is Provably False as Stated},pdfauthor={C. M. Hong},
pdfstartview=FitH,pdfkeywords={Gottlob Frege, complex numbers, parallelism, reflections, direct similarity, foundations of arithmetic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\simF}{\mathrel{\sim_{\!F}}}
\newcommand{\simS}{\mathrel{\sim_{\!*}}}
\newcommand{\parF}{\mathrel{\parallel_{\!F}}}
\title[Frege's final uniqueness theorem]{Frege's Final Uniqueness Theorem on the Geometric\\Foundations of Arithmetic Is Provably False as Stated}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25756349}{10.5281/zenodo.25756349}}
\begin{document}
\begin{abstract}
We disprove Theorem~10 of Frege's unfinished 1924--25 manuscript, which asserts that a ratio of directed intervals determines at most one point. In our counterexample, the distinct points $(0,1)$ and $(0,2)$ represent the same ratio. Both triangles are nondegenerate. Definition~6 allows a reflection to fix its input, so even intersecting lines pass Frege's test for parallelism. We show that the representatives of any nonreal ratio form a whole line with the origin removed. Requiring both reflections to move their inputs restores uniqueness. We extend the construction to real ratios and verify the proofs in Lean~4.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\vspace*{-1.55\baselineskip}
\section{The counterexample}

In \emph{Neuer Versuch der Grundlegung der Arithmetik}, Frege fixes an origin $O$ and a different point $A$ in a plane. By Definition~9, $X$ represents $PQ:PR$ if $OAX\simF PQR$, where $\simF$ denotes his similarity of ordered triangles. Theorem~10 states
\begin{equation}\label{ten}
 OAX\simF PQR\quad\text{and}\quad OAY\simF PQR
 \quad\Longrightarrow\quad X=Y.
\end{equation}
Frege writes “so ist $D$ derselbe Punkt wie $C$” \cite[p.~302]{G}. Here $C,D$ have become $X,Y$. The fragment ends with this theorem and gives no proof \cite[p.~281]{F}.

\medskip\noindent\textbf{The definitions.}
Write $s_\ell$ for reflection in $\ell$. In Definitions~1--4, incidence means being fixed by reflection, triangle symmetry reflects corresponding vertices in one line, and congruence uses two such reflections. Definitions~5--6 declare $\ell\parF m$ if there are points $B,C,D$ with
\begin{equation}\label{test}
 C=s_\ell(B),\qquad D=s_m(C),\qquad B,C,D\text{ on a common line}.
\end{equation}
Take $B$ on $\ell$. Then $C=B$, and a line contains $B$ and $D$ even if $D=B$. Thus
\begin{equation}\label{all}
 \ell\parF m\qquad\text{for every pair of lines }\ell,m.
\end{equation}
Definition~7 defines an intersection (\emph{Schnittpunkt}) as a common point of distinct lines. Definition~8 uses this term five times. Two lines intersect at $O$, and two transversals intersect them at $A,X$ and $U,V$, respectively. If the transversals are parallel by \eqref{test}, $O$ differs from $A,X,U$, and $OUV$ is congruent to $PQR$, then $OAX\simF PQR$. Frege's $(M,A,B,C,D)$ here are $(O,A,X,U,V)$.

\bigskip\noindent\textbf{The construction.}
Use the coordinate axes and put
\[
 O=(0,0),\quad A=(1,0),\quad U=(2,0),\quad V=(0,3),\quad X_t=(0,t).
\]
Translate $OUV$ by $(5,5)$ to obtain $PQR$. Reflection in $x+y=0$ followed by reflection in $x+y=5$ gives precisely this translation. For $t=1,2$ the transversals $AX_t$ and $UV$ have the required intersections, $O$ differs from all four points, and \eqref{all} applies. Thus
\[
 OAX_1\simF PQR,\qquad OAX_2\simF PQR,\qquad X_1\ne X_2.
\]
Only the auxiliary points of \eqref{test} need coincide. A tacit distinctness convention there would block the example. The German text requires that the points “in gerader Linie liegen” \cite[p.~301]{G}, with no explicit distinctness clause. Definition~1 uses fixed points, and Definitions~7 and~8 state inequalities expressly. Our claim concerns these written conditions.

\newpage
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.52cm,y=.52cm,font=\small]
\foreach \n/\offset/\jx/\jy in {1/0/4/-3,2/13/-2/6}{
\begin{scope}[shift={(\offset,0)}]
\draw[black!55,thin] (-2.6,0)--(4.65,0) (0,-3.55)--(0,6.55);
\draw[inkblue,thick] (-2.24,6.36)--(4.24,-3.36);
\draw[rust,thick,dashed] (-2.17,{3.17*\n})--({1+3.34/\n},-3.34);
\foreach \x/\y/\name/\where in {0/0/O/below left,1/0/A/below left,2/0/U/above right,0/3/V/right,0/\n/X_{\n}/left}{
\fill (\x,\y) circle(1.45pt) node[\where,inner sep=2.2pt] {$\name$};
}
\fill (\jx,\jy) circle(1.45pt);
\ifnum\n=1 \node[above right,inner sep=4pt] at (\jx,\jy) {$J_1$};
\else \node[below left,inner sep=4pt] at (\jx,\jy) {$J_2$};\fi
\node at (1,-4.05) {$J_{\n}=(\jx,\jy)$};
\end{scope}
}
\end{tikzpicture}
\caption{The dashed line $AX_t$ has equation $x+y/t=1$. The solid transversal $UV$ has equation $3x+2y=6$. Both reflections fix the crossing $J_t$, so $B=C=D=J_t$ satisfies \eqref{test} in each panel.}\label{fig}
\end{figure}
\section{All the points representing one ratio}

The counterexample uses only the forward implications of Frege's clauses. To determine the complete set of representatives, we now take Definitions~1--9 to specify all the ways of establishing the relations they introduce. We use whole lines. The counterexample itself lies on the positive rays in Frege's diagram, with $A$ between $O$ and $U$ and $X_t$ between $O$ and $V$.

Identify the plane with $\C$ and normalize $O=0$, $A=1$. For $Q\ne P$ put
\begin{equation}\label{z}
 z(P,Q,R)=\frac{R-P}{Q-P}.
\end{equation}
This is the coordinate of $R$ when $P$ and $Q$ are sent to $0$ and $1$ by a direct similarity. When $R\ne P$ it is the reciprocal of the usual quotient $PQ:PR$. Taking reciprocals preserves equality here. We use complex coordinates only to analyze the geometric definitions.

\begin{theorem}\label{line}
For every noncollinear $P,Q,R$, put $w=z(P,Q,R)$. Then
\[
 \{X: (0,1,X)\simF (P,Q,R)\}=\{tw:t\in\R,\ t\ne0\}.
\]
\end{theorem}
\begin{proof}
The distinct lines through $0$ contain $1$ and $X$, respectively, away from $0$. Thus $X$ is nonreal. The second transversal intersects the first line at $U\ne0$. It cannot contain $0$, since it would then coincide with that line, contrary to Definition~7. This proves $V\ne0$, an inequality omitted from the list in Definition~8. Write $U=a$, $V=bX$ with $a,b$ nonzero reals. A product of two reflections preserves \eqref{z}, so $w=V/U=(b/a)X$ and hence $X=(a/b)w$.

Conversely let $X=tw$ with $t$ real and nonzero. Take $U=-|Q-P|$ and $V=Uw$. Then $V$ lies on the line through $0$ and $X$. The map
\[
 \zeta\longmapsto P+\frac{Q-P}{U}\,\zeta
\]
sends $(0,U,V)$ to $(P,Q,R)$. It is a product of two reflections. For a translation take parallel mirrors separated by half the displacement in its direction. For a rotation take mirrors through its centre separated by half the directed angle. For the identity repeat a mirror. Equation~\eqref{all} supplies the remaining condition on the transversals.
\end{proof}

In particular $i$ and $2i$ represent the same class, whereas $1+i$ and $1+2i$ do not, since their real parts would force the multiplier to be $1$. Identifying the points in each punctured line therefore fails to respect addition by $1$.

\newpage
\section{Restoring uniqueness and recovering the real ratios}

\begin{proposition}\label{fix}
Add $B\ne C$ and $C\ne D$ to \eqref{test}, and call the resulting similarity $\simS$. Two ordered triples satisfy $\simS$ exactly when both are noncollinear and their coordinates \eqref{z} agree. The same conclusion holds if $B,C,D$ must be pairwise distinct.
\end{proposition}
\begin{proof}
The mirrors are the perpendicular bisectors of $BC$ and $CD$. Both segments have the same supporting line, so the mirrors have the same direction. Conversely, for mirrors of the same direction choose $C$ off both and put $B=s_\ell(C)$, $D=s_m(C)$. The common normal through $C$ contains all three points. Here $B=D$ holds precisely when the mirrors coincide, since a nontrivial segment has a unique perpendicular bisector.

The incidence argument in Theorem~\ref{line} forces both $OAX$ and $OUV$ to be noncollinear, and hence also $PQR$. Apply a direct similarity to the entire configuration so that the first triple becomes $(0,1,X)$. This preserves incidence, conjugates reflections to reflections and leaves the target coordinate $w$ unchanged. With $U=a$ and $V=bX$ as before, the two transversals now have the same direction. Hence $bX-a=k(X-1)$ for real $k$. Independence of $1,X$ over $\R$ gives $a=b=k$, whence $w=X$. For the converse take $t=1$ in the construction of Theorem~\ref{line}. Then $V-U=U(X-1)$, so the directions agree. Since $U<0$, the two transversals meet the real axis at different points $1$ and $U$. They are strictly parallel even when $|Q-P|=1$. Applying the inverse similarity to the entire configuration gives the required construction for the original triples.
\end{proof}

Neither inequality alone suffices, even with $B\ne D$. For distinct mirrors, taking $C$ on just the first yields $B=C\ne D$. Taking it on just the second yields $B\ne C=D$. Both choices work even for intersecting mirrors.

There is a separate existence issue. The incidence argument used no property of parallelism. Whatever test replaces Definition~6, a collinear target can never occur in Definition~8. Theorem~10 itself asserts only uniqueness.

\begin{proposition}\label{extend}
Suppose $Q,R\ne P$ and $Q',R'\ne P'$. Allow collinear triples. Their coordinates \eqref{z} are equal if and only if there are points $T,T'$ such that
\[
 PQT\simS P'Q'T'\qquad\text{and}\qquad PTR\simS P'T'R'.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{fix} the first comparison forces $T\ne P$ and $T'\ne P'$. The two comparisons give equal factors on the two sides of
\[
 \frac{T-P}{Q-P}\,\frac{R-P}{T-P}
 =\frac{T'-P'}{Q'-P'}\,\frac{R'-P'}{T'-P'}.
\]
Cancellation gives the assertion. Conversely, equality of the coordinates implies that the direct similarity sending $P,Q$ to $P',Q'$ also sends $R$ to $R'$. Choose $T$ off both lines $PQ,PR$ and let $T'$ be its image. All four triangles are nondegenerate, so Proposition~\ref{fix} applies twice.
\end{proof}
The new comparison agrees with $\simS$ on noncollinear triples and includes $Q=R$. For $Q\ne P$, $Q'\ne P'$ extend it to zero by matching $R=P$ exactly with $R'=P'$. In fact, on this domain the extended relation is precisely equality of \eqref{z}. The mixed case is impossible because just one coordinate would be zero. Thus, writing $\sim_E$ for the extension,
\[
 (0,1,X)\sim_E(P,Q,R)\quad\Longleftrightarrow\quad X=z(P,Q,R).
\]
This gives existence and uniqueness for every target with $Q\ne P$. For the opposite quotient, swap only the target points $Q$ and $R$. With the same relation and zero rule,
\[
 (0,1,X)\sim_E(P,R,Q)\quad\Longleftrightarrow\quad X=\frac{Q-P}{R-P}
 \qquad(R\ne P).
\]
In particular, $Q=P$ now gives $X=0$.

\newpage
\section{Text, prior work and formal verification}

\noindent\textbf{Textual scope.}
“Final” refers to the last numbered statement of the fragment. Frege presents Theorem~10 first in terms of similarity and then in terms of correspondence. Both lead to \eqref{ten}. The German text \cite[pp.~300--302]{G} and the English translation \cite[pp.~280--281]{F} give different but equivalent versions of Definition~4. In the German, two triangles are obtained by reflecting one common triangle. In the English, two successive reflections carry one triangle to the other. Reflecting twice in the first mirror gives the identity, so the conditions are equivalent.

Frege's diagram shows the familiar configuration of the intercept theorem. If one reads ordinary parallelism into that diagram, uniqueness follows by Proposition~\ref{fix}. The question here is whether the preceding clauses already secure this result. Allowing a fixed point in the primitive reflection relation is essential to Frege's definition of incidence. The two movement conditions therefore belong in Definition~6.

\smallskip\noindent\textbf{Earlier discussions.}
Von Kutschera \cite[p.~139]{V} already identifies an error on Frege's p.~301. His objection concerns the abstraction needed to introduce a ratio. Dathe \cite[p.~342]{D} also stresses the unfinished account of ratios and the proposed treatment of real numbers by collinear intervals. Klement \cite[\S6]{K} situates the turn to complex numbers within Frege's changing conception of number.

Anatriello \cite[p.~96, Fig.~1]{A2} reproduces the equal-ratio diagram and relates it to the intercept theorem. See also the geometric approach of Anatriello, Tortoriello and Vincenzi \cite{A} and the proposal of Simons \cite{S}. The question addressed here arises even if ratios are treated simply as comparisons of triples. It concerns the repeated points in Definition~6 and their effect on the uniqueness asserted in Theorem~10. Proposition~\ref{extend} is a proposed extension of the fragment.

\smallskip\noindent\textbf{Formal verification.}
The supplementary ZIP contains \texttt{Frege.lean} at its top level, with build instructions and the verification log for Lean~4.28.0 and Mathlib. A line is represented by its reflection $\zeta\mapsto c\overline{\zeta}+d$, with $c\bar c=1$ and $c\bar d+d=0$. Its points are the fixed points. The formalization derives the geometry of these lines and implements Definition~8 with four lines and five intersections. It proves the counterexample (\texttt{frege\_false}), the classification (\texttt{literal\_iff}, \texttt{punctured\_line}), both repairs (\texttt{repaired\_iff}, \texttt{strict\_iff}), the exclusion of real coordinates (\texttt{missing}) and the extension (\texttt{auxiliary}, \texttt{full}, \texttt{allRatios}). The last two displays of \S3 are \texttt{normalized} and \texttt{opposite\_quotient}. The choice of interpretation and questions of historical priority remain matters of textual evidence.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}